\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Products with prescribed prime factors in arithmetic progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\ov}{\overline}

\newcommand{\cR}{\mathcal R}
\newcommand{\cK}{\mathcal K}

\newcommand{\cP}{\mathcal P}
\newcommand{\ph}{\varphi}
\newcommand{\mm}{\mathbf m}
\newcommand{\bn}{\mathbf n}
\newcommand{\hh}{\mathbf h}
\newcommand{\bu}{\mathbf u}
\newcommand{\bv}{\mathbf v}
\newcommand{\be}{\mathbf e}

\newcommand{\cond}{\operatorname{cond}}
\newcommand{\Val}{\mathcal V}
\newcommand{\les}{\ll_*}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\Large\bfseries Products with prescribed prime factors\\[3pt]
in arithmetic progressions\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $d_k$ count ordered factorizations into $k$ positive integers.
For every fixed $k\ge1$ and $0<\eta<1/96000$, we prove that
there are $\kappa,\sigma>0$ such that
\[
 \sum_{q\le X^{1/2+\eta}}
 \sum_{\substack{1\le |a|,b\le X^\kappa\\(ab,q)=1}}
 \max_{y\le X}\abs{
 \sum_{\substack{n\le y\\bn\equiv a\bmod q}} d_k(n)
 -\frac{1}{\ph(q)}\sum_{\substack{n\le y\\(n,q)=1}}d_k(n)}
 \ll X^{1-\sigma}.
\]
This gives a power saving in the problem considered by Runbo Li.
For any fixed $C>0$ we can prescribe the allocation among
the factors of every prime up to $(\log X)^C$ and every
prime occurring at least twice in the product. We sum the absolute errors over all prescriptions
and allow each one its own convex region in the logarithms
of the factors. We also obtain a bound summed over every possible
greatest common divisor with the modulus. The analytic input
is a distribution estimate for rectangular products from
\emph{Primes in short intervals and residue classes of small
rational height}. One long interval restores the small
conductors. A divisor expansion separates the restrictions on
prime factors from the geometry of the region.
\end{abstract}
\tableofcontents
\clearpage
\section{Divisor functions and individual factorizations}\label{sec:main}

How much can we specify about a factorization while still
counting its product in an arithmetic progression?
For example, write $n=m_1m_2m_3m_4\le X$ and require
\[
 m_1\le m_2\le m_3\le m_4,\qquad
 m_1m_2\ge m_4,\qquad (m_2,m_4)=1.
\]
We may count just the tuples for which the largest square
dividing $n$ has a given value. We shall add the absolute
errors over these values, even if we choose a different
progression for each one. The range of moduli includes
every $q\le X^{0.50001}$. The allowed progressions include
$2n\equiv1\bmod q$ for every odd $q$.

\subsect{Residue classes}
For a residue $s$ modulo $q$, put $d=(s,q)$ and write
\begin{equation}\label{eq:D}
 D_q(n;s)=\ind_{n\equiv s\bmod q}
                   -\frac{\ind_{(n,q)=d}}{\ph(q/d)}.
\end{equation}
The second term is the average over the $\ph(q/d)$ classes
with the same greatest common divisor. In particular
$D_1=0$. Let $\cR_q(U)$ be the set of units $r$ modulo $q$
such that for some $e\mid q$, $e\le U$, one has
\begin{equation}\label{eq:R}
 br\equiv a\bmod{q/e},\qquad (ab,q/e)=1,\qquad
 1\le |a|\le U,\quad 1\le b\le U.
\end{equation}
We use the single unit class modulo 1. In the notation of
\cite{Heights} this set is $\cR_q^+(U)$. Count each class once.
For $d\mid q$ we admit all the classes $d r\bmod q$ with
$r\in\cR_{q/d}(U)$. There is no upper bound on $d$ other than $q$.
For prime $q>U$ we have at most $2U^2$ choices among the
nonzero classes. The size of this list limits the scope of
the result.

\begin{thm}\label{th:dk}
Let $k\ge1$ be a fixed integer and $0<\eta<1/96000$.
There are $\kappa,\sigma>0$ such that, for $X\ge3$,
\begin{equation}\label{eq:dk}
 \sum_{q\le X^{1/2+\eta}}\sum_{d\mid q}
 \sum_{r\in\cR_{q/d}(X^\kappa)}
 \sup_{I\subseteq(0,X]}\abs{\sum_{n\in I}d_k(n)D_q(n;dr)}
                              \ll X^{1-\sigma},
\end{equation}
where $I$ runs over intervals and $d_k(n)$ is the number
of ordered factorizations of $n$ into $k$ positive integers.
\end{thm}

Taking $d=1$ gives the estimate in the abstract after decreasing
$\kappa$, since each class occurs for at most $2X^{2\kappa}$
pairs. For a fixed nonzero integer $a$ and large $X$, one may
also sum over all $q$, including $(a,q)>1$, using $d=(a,q)$
and $r=a/d$.

\subsect{Which prime factors may we prescribe?}
Write $\Pi(\mm)=m_1\cdots m_k$ and
$\log\mm=(\log m_1,\ldots,\log m_k)$. All tuple entries are
positive integers. Fix $B\ge1$, $0<\delta<1/2$ and a set
$\cP$ of primes, allowed to depend on $X$, with
\begin{equation}\label{eq:sparse}
          \sum_{\substack{p\in\cP\\p\le X}} p^{-1+\delta}
                         \le B(\log X)^{1-\delta}.
\end{equation}
We may include all primes up to $(\log X)^C$ for any fixed
$C>0$ by taking $\delta<1/(1+C)$ and $X$ large, as is seen by
summing over integers. For a positive integer $W$ let
$\Val_W(\mm)$ be the tuple $\hh$ given by
\begin{equation}\label{eq:val}
 h_i=\prod_{\substack{p\mid n\\
            p\in\cP\ \text{or}\ p\mid W\ \text{or}\ p^2\mid n}}
               p^{v_p(m_i)},\qquad n=\Pi(\mm).
\end{equation}
Here $v_p$ denotes the $p$-adic valuation. For instance, a prime
dividing two distinct entries is recorded in both entries.
After division by $h_i$, the remaining entries are squarefree,
pairwise coprime, and coprime to $W\Pi(\hh)$.

To state the bound, let
\[
  \mathcal D(q,s;W,\hh,\cK)=
     \sum_{\substack{\Pi(\mm)\le X,\ \Val_W(\mm)=\hh\\
                      \log\mm\in\cK}}
        D_q(\Pi(\mm);s).
\]
\begin{thm}\label{th:tuple}
Fix $k,\eta$ as in Theorem~\ref{th:dk}, and fix $B,\delta$
as above. There are $\kappa,\sigma>0$ such that, uniformly
for $X\ge3$ and $\cP$ satisfying \eqref{eq:sparse},
\begin{align}
 &\sum_{q\le X^{1/2+\eta}}\sum_{d\mid q}
   \sum_{r\in\cR_{q/d}(X^\kappa)}
   \max_{1\le W\le X^B}\ \sum_{\hh}\tau(\Pi(\hh))^B
   \sup_{\cK}\abs{\mathcal D(q,dr;W,\hh,\cK)}
                    \ll X^{1-\sigma} .\label{eq:tuple}
\end{align}
Here $\tau=d_2$ and $\cK$ ranges over all convex subsets of
$\R^k$. The implied constant depends only on $k,\eta,B,\delta$.
\end{thm}

Thus $W$ may be chosen after $q,d,r$ and before $\hh$.
The region may also depend on $\hh$. The error is absolute.
It may exceed the main term for a rare prescription. The sum over $\hh$ is finite since
$\Pi(\hh)\le X$ whenever a tuple contributes. In the opening
example the inequalities become half-spaces, coprimality is
equivalent to $(h_2,h_4)=1$, and the largest square dividing
$n$ equals the largest square dividing $\Pi(\hh)$. For instance, take
\[
  \mm=(6,10,33,49),\quad \cP=\{2,3\},\quad W=1.
\]
We have $\hh=(6,2,3,49)$. The entries left over are
$1,5,11,1$. The product of the recorded entries is $42^2$,
the largest square dividing $6\cdot10\cdot33\cdot49$.
Taking $W=5$ changes the second entry of $\hh$ to 10
and leaves the largest square unchanged.

A product interval is a slab in logarithmic coordinates.
Using this slab and summing over $\hh$ proves
Theorem~\ref{th:dk} from Theorem~\ref{th:tuple}.

\begin{cor}\label{cor:mult}
Under the hypotheses of Theorem~\ref{th:tuple},
\eqref{eq:dk} holds with $d_k(n)$ replaced by $f(n)$
and with the following additional freedom. For each
$q,d,r$ one may also take the supremum over multiplicative
functions $f$ satisfying
\begin{equation}\label{eq:mult}
 \begin{split}
 &|f(p^j)|\le (j+1)^B\quad (j\ge1),\\
 &f(p)=k\quad (p\notin\cP,\ p\nmid W)
                 \quad\text{for some }1\le W\le X^B.
 \end{split}
\end{equation}
The constants are those of Theorem~\ref{th:tuple}.
\end{cor}

\begin{proof}
For $H=\Pi(\Val_W(\mm))$ the integers $H$ and $n/H$ are
coprime, and $H$ depends only on $n=\Pi(\mm)$ and the
chosen prime set and $W$. Every prime of $n/H$ occurs just
once and has $f(p)=k$. Hence
\[
       f(n)=d_k(n)\frac{f(H)}{d_k(H)},\qquad
             \abs{\frac{f(H)}{d_k(H)}}\le\tau(H)^B.
\]
Use the weight on the right in Theorem~\ref{th:tuple}
with the slab corresponding to $I$.
\end{proof}

Examples include $\mu^2d_k$, $k^{\omega(n)}$ with $\omega(n)$
the number of distinct prime factors, and $d_u d_v$ with
$k=uv$. A fixed positive integral power $\tau^j$ corresponds
to $k=2^j$. We may take $B$ as large as necessary for these
examples.

\Needspace{12\baselineskip}
\section{Earlier estimates and the proof}\label{sec:context}

\subsect{The fixed class}
For each fixed $a\ne0$, Runbo Li \cite[Theorem~1.1 and the
following remark]{Li} proves
\[
  \sum_{\substack{q\le X^{1/2+\eta}\\(a,q)=1}}
      \max_{y\le X}\abs{\sum_{n\le y}d_k(n)D_q(n;a)}
                         \ll_{k,a,\eta,A}X(\log X)^{-A}
\]
for every $A>0$ and $0<\eta<1/96000000$.
His proof uses the method of third-order uniformity of
Zhou \cite{Zhou}. On page~3 Li suggests using the cubic
norm estimate of \cite{Cubic} to increase the exponent.
Theorem~\ref{th:dk} implements this suggestion through a
rectangular estimate from \cite{Heights}. It reaches every
$\eta<1/96000$ with a power saving. Theorem~\ref{th:tuple}
gives this saving at the level of individual restrictions
on factorizations.

For $k=1$ the ordinary interval estimate is elementary. For
$k=2,3$ much larger exponents are known. See Grimmelt and
Merikoski \cite[Theorem~1.1]{GM} for almost all moduli near
$X^{2/3}$ when $k=2$, Fouvry, Kowalski and Michel
\cite[Theorem~1.2]{FKM3} for an average over primes up to
$X^{9/17-\eps}$ when $k=3$, and Sharma
\cite[Theorem~1.1]{Sharma} for individual squarefree moduli
up to $X^{1/2+1/30-\eps}$ in the latter problem.
For $k\ge4$, Wei, Xue and Zhang \cite[Theorem~1]{WXZ}
obtain a saving exponential in $-\sqrt{\log X}$ beyond the
square root for squarefree moduli with a large smooth
divisor. Nguyen \cite[Theorem~1]{Nguyen} proves a power
saving up to $X^{293/584}$ on a restricted family of
squarefree moduli. Here the factorization of $q$ is unrestricted.

\subsect{Longer ranges}
For a common representative $a$, Fouvry and Radziwi\l\l\
\cite[Corollaries~1.2 and 1.3]{FR} reach $X^{17/33-\eps}$
with an error $O_\eps(X(\log X)^{-1+\eps})$ on dyadic
intervals. Their results include general multiplicative
functions satisfying divisor and Siegel--Walfisz conditions.
Corollary~\ref{cor:mult} assumes more on the values at primes.
For developments on the underlying unbalanced convolutions,
see Wright \cite{WrightI}, Pascadi \cite{PascadiFractions},
Arzeno \cite{Arzeno} and \cite{Pairs}. In a different range,
\cite[Theorems~2.1--2.3]{Projection} gives estimates for
$d_k$ and restricted products up to $X^{1-\eps}$ with fixed
logarithmic savings relative to the natural scales. The choice
of representative, the size of the exceptional set and the
precision of the error are important in these comparisons.

\subsect{Shifted sums}
For $d_k(n)\tau(n+h)$ with $k\ge4$, Drappeau
\cite[Theorem~1.5]{Drappeau} for $h=1$ and Topacogullari
\cite[Theorem~1.1]{Topa} for a range of shifts give asymptotic
formulae with power savings. Drappeau and Topacogullari
\cite[Theorem~1.2]{DT} treat $\sum f(n)\tau(bn-a)$ for a broad
class of multiplicative functions with periodic values at primes.
They also note after their Theorem~1.3 that their argument
gives a power saving for the positive integral divisor orders.
We obtain a local average with a power saving for the functions
in Corollary~\ref{cor:mult}. In Section~\ref{sec:shifts} we
retain the absolute values over the smaller divisors, allowing
weights and a separate choice of $a,b$ for each divisor.

\subsect{The main steps}
The estimate from \cite{Heights} removes the characters of
small conductor. For products of intervals the original factors
allow us to put back their contribution with a power saving
(Section~\ref{sec:boxes}). Positivity on boundary cells then
permits the region to depend on the class (Section~\ref{sec:geometry}).
We expand the prescription \eqref{eq:val} over divisors.
An unobserved prime occurring exactly once cancels in this
expansion. This makes the remaining large divisors sparse,
but their contribution must still be estimated after choosing
the class. Section~\ref{sec:prescribe} treats the common prime
set and the primes of $W$ separately for this reason.
In Section~\ref{sec:gcd} a unique factorization of the common
divisor among the entries yields the full result.

\section{Products of intervals}\label{sec:boxes}

Write $m\sim M$ for $M<m\le2M$. Write $A\les B$ to mean
$A\ll_\eps x^\eps B$ for every $\eps>0$ at the current scale
$x$, or with $X$ in place of $x$ when working at scale $X$.
We use $\tau(n)\ll_\eps n^\eps$ and $q/\ph(q)\ll\log(2q)$.
A coefficient bounded by $\tau(n)^C$ for some fixed $C$ will
be called divisor-bounded.

\subsect{Input}
For a unit $r$ define
\[
 E_{q,F}(n;r)=\ind_{n\equiv r\bmod q}
 -\frac1{\ph(q)}
      \sum_{\substack{\chi\bmod q\\ \cond\chi\le F}}
           \ov{\chi(r)}\chi(n).
\]
The characters vanish outside the units, and $\cond\chi$ is
the conductor of the inducing primitive character. We use
the following estimate from a preprint.

\begin{prop}[\cite{Heights}, Proposition 3.1 and Corollary 3.2]
\label{prop:input}
Fix $0<\theta<1/96000$ and a divisor bound. Take $j\le14$
variables $m_i\sim M_i$, $M_i\ge1$, with $P=\prod M_i\asymp x$.
Let $c_i(m_i)$ be divisor-bounded coefficients independent
of $q$ and $r$. For $M_i\ge P^{0.16}$ they must be indicators
of subintervals of the corresponding dyads.
For each sufficiently small fixed $\nu>0$ there are
$\omega,\sigma_0>0$ such that
\begin{equation}\label{eq:input}
 \sum_{q\sim Q}\max_{r\in\cR_q(x^\omega)}
 \abs{\sum_{m_i\sim M_i}
    \left(\prod_i c_i(m_i)\right) E_{q,F}(\Pi(\mm);r)}
 \ll x^{1-\sigma_0}
\end{equation}
uniformly for $1\le Q\le x^{1/2+\theta}$ and
$x^\nu\le F\le x^{2\nu}$.
\end{prop}

We use $F=x^\nu$ throughout this section. We need to allow
arbitrarily many interval factors, with their number fixed
before $x$ tends to infinity.

\begin{lem}\label{lem:box}
Fix $k\ge1$ and $0<\theta<1/96000$. For $1\le j\le k$,
suppose $M_i\ge1$, $P=\prod M_i\asymp x$, and
$I_i\subseteq(M_i,2M_i]$ are intervals. There are
$\omega,s>0$ such that
\begin{equation}\label{eq:box}
 \sum_{q\le x^{1/2+\theta}}
   \max_{r\in\cR_q(x^\omega)}
      \abs{\sum_{m_i\in I_i}D_q(\Pi(\mm);r)}
                                   \ll x^{1-s}.
\end{equation}
The intervals are fixed throughout the sum over $q$.
\end{lem}

\begin{proof}
First replace $D_q$ by $E_{q,F}$. Start with one block for
each $i$ and use the scale $\prod_{i\in J}M_i$ for a block
$J$. While the product of the two smallest scales is at most
$P^{0.159}$, merge those blocks. Stop also if just one block
remains. If there are $l\ge2$ final blocks, the product of
their pairwise products is $P^{l-1}$. Thus
\[
               0.159\,l(l-1)/2<l-1,\qquad l\le12
\]
for $P>1$. Each merged block has scale at most $P^{0.159}$.

For such a block of scale $M$ use the number of representations
of its product as coefficient. This is at most $\tau(m)^k$
at $m$, since every factor divides $m$. Split its support
in $(M,2^k M]$ into dyads of scales $2^aM$,
$0\le a<k$. The product $P'$ of the new scales satisfies
$P\le P'\ll_k P$. For sufficiently large $P$,
\[
                 2^k P^{0.159}<(P')^{0.16}.
\]
Thus every block above the threshold in
Proposition~\ref{prop:input} is an original interval.
Apply the proposition on each of the $O_k(1)$ resulting boxes
and sum over dyadic $Q$. The term $q=1$ vanishes.

To restore the nonprincipal characters of conductor $f\le F$,
return to the original intervals. Choose one with
$M_i\ge P^{1/j}\gg_k x^{1/k}$. If $\chi^*$ induces
$\chi\bmod q$, then
\[
 \sum_{m\in I_i}\chi(m)=
 \sum_{b\mid q}\mu(b)\chi^*(b)\sum_{u\in I_i/b}\chi^*(u)
                   \ll f\tau(q).
\]
Each inner sum has complete periods of sum zero and a remainder
of length at most $f$. There are at most $f$ characters for
each $f\mid q$. The other intervals cost $O_k(x^{1-1/k})$.
The total cost after division by $\ph(q)$ and summation is
\[
 \ll x^{1-1/k}F^2\sum_{q\le x^{1/2+\theta}}\frac{\tau(q)^2}{\ph(q)}
                 \les x^{1-1/k+2\nu}.
\]
Choose $\nu<1/(4k)$ admissible in Proposition~\ref{prop:input}.
Only the principal character remains in the subtracted term,
which gives \eqref{eq:box} for a sufficiently small $s>0$.
\end{proof}

\section{Regions chosen after the modulus}\label{sec:geometry}

A rectangular estimate for fixed intervals suffices for
a supremum over convex regions. We give the boundary argument
since the sets may have empty interior, and some factors
may be much shorter than the others.

\begin{lem}\label{lem:grid}
Subdivide a unit cube in $\R^j$ into $L^j$ congruent coordinate
cubes. At most $O_j(L^{j-1})$ closed small cubes meet both a
convex set $K$ and its complement.
\end{lem}

\begin{proof}
Every such cube contains a point on the boundary of
$\ov K$. Indeed, if $\ov K$ has interior then
$\operatorname{int}\ov K=\operatorname{int}K$ by convexity
(one can approximate the vertices of a small enclosing simplex
by points of $K$). Use a segment in the cube. For empty interior
any point of $K$ suffices.

Choose a boundary point $v$ and a supporting unit normal $u$
there, with $u\cdot(w-v)\le0$ for $w\in\ov K$. Such a normal
is obtained by projecting exterior points tending to $v$ onto
$\ov K$ and passing to a limit of the unit outward directions.
Assign the cube an index $i$ where $|u_i|$ is largest, and
the sign of $u_i$. Fix this pair and all grid indices other
than $i$. For a second cube with the same data and chosen point
$v'$, the two supporting inequalities give
\[
                        |v_i-v'_i|\le(j-1)/L.
\]
Indeed the other coordinates differ by at most $1/L$ and
the signs in the $i$-th coordinate agree. There are $O_j(1)$
possible indices left in that coordinate. Summation gives
the claim.
\end{proof}

\begin{prop}\label{prop:convex}
Fix $k\ge1$ and $0<\theta<1/96000$. There are $\lambda,c>0$
such that
\begin{equation}\label{eq:convex}
 \sum_{q\le X^{1/2+\theta}}
   \max_{r\in\cR_q(X^\lambda)}
    \sup_{\cK}\abs{\sum_{\substack{\Pi(\mm)\le X\\\log\mm\in\cK}}
                         D_q(\Pi(\mm);r)}
             \ll X^{1-c},
\end{equation}
where $\cK$ is convex in $\R^k$.
\end{prop}

\begin{proof}
Choose $\theta<\theta'<1/96000$, then $0<\alpha<1/4$
such that $1/2+\theta<(1-\alpha)(1/2+\theta')$.
Split each coordinate into the singleton 1 and dyads
$(2^i,2^{i+1}]$, $i\ge0$. Hold the singletons fixed.
Write $x$ for the product of the remaining scales, with
empty product 1. Boxes with $x<X^{1-\alpha}$ have products
at most $2^k X^{1-\alpha}$. Since $d_k(n)\le\tau(n)^k$,
the cost of these boxes together is
\[
  \les\sum_{q\le X^{1/2+\theta}}
       \left(\frac{X^{1-\alpha}}{q}+1+
                            \frac{X^{1-\alpha}}{\ph(q)}\right)
        \les X^{1-\alpha}+X^{1/2+\theta}.
\]
This bound holds even if the region and the class depend on $q$.

On each of the $O_k((1+\log X)^k)$ other boxes with $x\le X$,
apply Lemma~\ref{lem:box} at $\theta'$, taking
$\lambda<(1-\alpha)\omega$. To make the intervals independent
of the modulus, choose $0<\beta<\min(1/(2k),s/(2k))$ and
put $L=\lceil x^\beta\rceil$. For the scales $M_i\le L$
fix the integer values one at a time. At least one scale
exceeds $L$ when $x$ is large. Divide each remaining interval
into $L$ equal parts in logarithmic coordinates, choosing
half-open intervals to partition the integers. The resulting
$O_k(L^k)$ cells are products of intervals in the original
coordinates, including intervals selecting a single integer.
Use the original dyadic scales even for such intervals.

For each choice of the fixed integers, intersect the corresponding
section of $\cK$ with the half-space $\sum\log m_i\le\log X$.
If there are $j$ remaining coordinates, at most
$O_k(L^{j-1})$ cells meet both this set and its complement,
by Lemma~\ref{lem:grid} after rescaling. Each small interval
at a scale $M_i>L$ contains $O(M_i/L)$ integers. Multiplying
these bounds and summing over the fixed values gives
$O_k(x/L)$ tuples in all the boundary cells of the box.

For a cell $C$ let $A_C,B_C$ be the count in the class and
its mean over the unit classes. The absolute discrepancy on
any part of $C$ is at most
$\max(A_C,B_C)\le |A_C-B_C|+B_C$. For each $q,r$ the cost
of the entire section of the box is therefore bounded by
\[
        \sum_{\text{all cells }C}|A_C-B_C|
                            +O_k\left(\frac{x}{L\ph(q)}\right).
\]
The right hand side is independent of the region.
Maximizing and summing now costs
$\les L^k x^{1-s}+x/L$, by Lemma~\ref{lem:box} and
$X^{1/2+\theta}\le x^{1/2+\theta'}$. Both terms save a power.
\end{proof}

We may impose a second convex constraint on $\mm$ in the
original coordinates. Indeed the boundary of an intersection
only adds the boundary cells of the second constraint. In
coordinates rescaled to $(1,2]^j$ the side lengths of the same
grid are between $(\log 2)/L$ and $2/L$. These two inequalities
suffice for the proof of Lemma~\ref{lem:grid}. All subsequent
changes of variables are coordinatewise dilations, preserving
this additional freedom.

\section{Prescribing the prime factors}\label{sec:prescribe}

We first prove Theorem~\ref{th:tuple} for $d=1$.
The prime factors occurring just once are decisive. Outside
$\cP$ and the prime divisors of $W$, such a prime changes
no entry of $\Val_W$. This removes it from the support
of a divisor expansion.

\subsect{The expansion}
Write $\bu\mid\mm$ for divisibility in every coordinate.
For fixed $W,\hh$ put
\[
  w_{\hh,W}(\mm)=\ind_{\Val_W(\mm)=\hh},\qquad
  g_{\hh,W}(\bu)=\sum_{\be\mid\bu}w_{\hh,W}(\be)
                                      \prod_i\mu(u_i/e_i).
\]
Möbius inversion gives
$w_{\hh,W}(\mm)=\sum_{\bu\mid\mm}g_{\hh,W}(\bu)$.
For $D=\Pi(\bu)$ we have
\begin{equation}\label{eq:g}
            \sum_{\hh}\tau(\Pi(\hh))^B|g_{\hh,W}(\bu)|
                            \le\tau(D)^{k+B}.
\end{equation}
Indeed, for each $\be\mid\bu$ exactly one $\hh$ occurs,
$\Pi(\hh)\mid D$, and the number of choices of $\be$ is at
most $\tau(D)^k$.

Suppose a prime $p\notin\cP$, $p\nmid W$ divides $D$ exactly
once. It occurs in a unique $u_i$. Pair the terms with $p\nmid e_i$
with those obtained by replacing $e_i$ by $p e_i$. The two
values of $w_{\hh,W}$ agree and the Möbius products add to
zero. Consequently, on the support of $g_{\hh,W}$, one has
\begin{equation}\label{eq:support}
   D=ST,\qquad S\mid W,\qquad
   T\in\mathcal T=\{t\ge1:\ p\notin\cP,\ p\mid t
                                      \ \Longrightarrow\ p^2\mid t\}.
\end{equation}
Here $S$ can be taken to be the product of those $p\notin\cP$
which divide $D$ exactly once. For every fixed $A\ge0$,
\begin{equation}\label{eq:rankin}
        \sum_{\substack{T\le X\\T\in\mathcal T}}
                      \frac{\tau(T)^A}{T^{1-\delta}}\les 1.
\end{equation}
For $p\le X$ the local sum beyond the constant term is
$O_{A,\delta}(p^{-2+2\delta}+\ind_{p\in\cP}p^{-1+\delta})$.
The first series converges and \eqref{eq:sparse} bounds
the second by $o(\log X)$. This proves \eqref{eq:rankin}.

\subsect{Small divisors}
To establish the unit case, start with a maximum over
$r\in\cR_q(X^\rho)$ in place of its sum. Choose
$\eta<\theta<1/96000$, and take $\lambda,c$ from
Proposition~\ref{prop:convex}, decreasing $c$ to be less than 1.
Fix $0<\zeta<1/4$ so that
\begin{equation}\label{eq:margin}
 1/2+\eta<(1-\zeta)(1/2+\theta),\qquad
               2\zeta<(1-\zeta)\lambda.
\end{equation}
Take $0<\rho<\zeta\delta/12$.

Insert the divisor expansion and put $m_i=u_i v_i$.
If $(D,q)>1$ both terms of \eqref{eq:D} vanish. Otherwise
\begin{equation}\label{eq:scale}
 D_q(D\Pi(\bv);r)=D_q(\Pi(\bv);r\ov D),\qquad
              r\ov D\in\cR_q(DX^\rho).
\end{equation}
The latter assertion follows by multiplying $b$ in
\eqref{eq:R} by $D$. For $D\le X^\zeta$ set $Y=X/D$.
Then $\Pi(\bv)\le Y$ and the new convex region is
$\cK-\log\bu$. By \eqref{eq:margin},
$X^{1/2+\eta}\le Y^{1/2+\theta}$ and $DX^\rho\le Y^\lambda$.

For each $\bu$, take the supremum over all translated regions
before using \eqref{eq:g}. This removes the dependence on
$\hh$ and $W$, including the choice of $W$ after the modulus.
Proposition~\ref{prop:convex} at $Y$ now bounds the total over
small divisors by
\[
 \ll\sum_{D\le X^\zeta}d_k(D)\tau(D)^{k+B}(X/D)^{1-c}
                     \les X^{1-c+\zeta c}.
\]

\subsect{Large divisors}
For $D>X^\zeta$ the factorization \eqref{eq:support} gives
$S>X^{\zeta/2}$ or $T>X^{\zeta/2}$. For a given product
$n=\Pi(\mm)$, all representations $\mm$, choices
$\bu\mid\mm$ and weights in \eqref{eq:g} cost at most
$\tau(n)^{3k+B}$ in total. Thus we can drop all the geometric
conditions, retain only the necessary divisibility on $n$,
and use $\tau(n)^{3k+B}\les1$.

First consider $S>X^{\zeta/2}$. For given $q,r,W$ we have
at most $\tau(W)$ possible divisors $S$. Only $(S,q)=1$
contributes. For each such $S$, the count of multiples in
the class is at most $X/(Sq)+1$ and the mean is at most
$X/(S\ph(q))$. Since $W\le X^B$, this costs in total
\begin{equation}\label{eq:Wtail}
                    \les X^{1-\zeta/2}+X^{1/2+\eta}
\end{equation}
even after the maxima.

For $T>X^{\zeta/2}$ we use that $\mathcal T$ is the same
for every $q$. The number of possible products $n$ is at most
\[
 \sum_{\substack{X^{\zeta/2}<T\le X\\T\in\mathcal T}}
                         X/T\les X^{1-\zeta\delta/2}
\]
by \eqref{eq:rankin}. The mean terms cost at most the same
up to a factor $X^{o(1)}$. If one of these $n$ contributes
to a count for $q$, then $q/e\mid bn-a$ for some
$e,|a|,b\le X^\rho$ as in \eqref{eq:R}.
Here $bn-a\ne0$ since $n>X^{\zeta/2}>X^\rho$.
For a fixed triple there are at most $\tau(|bn-a|)$
possibilities for $q$. This gives the bound
\begin{equation}\label{eq:Ttail}
                  \les X^{1-\zeta\delta/2+3\rho}
\end{equation}
for the count terms. Our choice of $\rho$ gives a power
saving in both \eqref{eq:Wtail} and \eqref{eq:Ttail}.

This proves the assertion with a maximum over $r$ and some
saving $s>0$. Each $e\mid q$, $e\le U$, and each pair
$a,b$ in \eqref{eq:R} give at most $e$ lifts. Hence
$|\cR_q(U)|\le 2U^3\tau(q)$. Taking
$0<\kappa<\min(\rho,s/6)$ proves the assertion with the
sum over $r$ when $d=1$.

\section{All greatest common divisors}\label{sec:gcd}

A common divisor of the residue and the modulus can be large.
We remove it before using the estimate for unit classes. The
condition on the product becomes an exact allocation of that
divisor among the entries.

\begin{proof}[Completion of the proof of Theorem~\ref{th:tuple}]
Write $q=dQ$, $Y=X/d$. For a unit $r\bmod Q$,
\begin{equation}\label{eq:reduce}
  D_{dQ}(n;dr)=
  \begin{cases}
    D_Q(n/d;r)&\text{if }d\mid n,\\
    0&\text{otherwise}.
  \end{cases}
\end{equation}
This holds also when $d$ and $Q$ have a common prime.
We have $Y\ge X^{1/2-\eta}$ and
\[
            Q\le X^{1/2+\eta}/d\le Y^{1/2+\eta}.
\]

For each $\mm$ with $d\mid\Pi(\mm)$, successively take
$u_i$ to be the greatest common divisor of $m_i$ and the
part of $d$ still to be assigned. The full divisor is assigned
since $d\mid\Pi(\mm)$. For a fixed allocation $\bu$ with
$\Pi(\bu)=d$ this gives exactly the tuples
\begin{equation}\label{eq:allocation}
     m_i=u_i v_i,\qquad
                   (v_i,u_{i+1}\cdots u_k)=1\quad (1\le i\le k).
\end{equation}
Indeed, the greatest common divisor at step $i$ is
$u_i(v_i,u_{i+1}\cdots u_k)$.

Use the unit estimate for $\bv$ at scale $Y$, with the same
$\cP$ and with $W'=dW$. The tuple $\hh'=\Val_{W'}(\bv)$
determines each test in \eqref{eq:allocation} since $u_i\mid d$.
It also determines $\hh=\Val_W(\mm)$.
For $p\nmid d$ the entries of $\hh$ and $\hh'$ have the same
$p$-adic valuations. For $p\mid d$, all the valuations of the
$v_i$ are known from $\hh'$, so those of the $m_i$ are known
as well. In particular
\begin{equation}\label{eq:hbound}
 \Pi(\hh)\mid d\,\Pi(\hh'),\qquad
 \tau(\Pi(\hh))^B\le\tau(d)^B\tau(\Pi(\hh'))^B.
\end{equation}
Split the sum for each $\hh$ according to $\hh'$.
Each admissible $\hh'$ contributes to just one $\hh$ at
fixed $\bu,W$. We may take the supremum over all translated
regions for each $\hh'$ separately.

For definiteness put $B'=(B+1)/(1/2-\eta)$.
Then $W'\le Y^{B'}$ and \eqref{eq:sparse} holds at $Y$
with $B'$ in place of $B$. Let $\kappa_0,s>0$ be the
unit-case exponents for $B'$, with $s<1$. Choose
$\kappa=(1/2-\eta)\kappa_0$ so that $X^\kappa\le Y^{\kappa_0}$.
By \eqref{eq:reduce}--\eqref{eq:hbound}, the left side
of \eqref{eq:tuple} is at most
\[
 \ll\sum_{d\le X^{1/2+\eta}}
      d_k(d)\tau(d)^B(X/d)^{1-s}
                      \les X^{1-(1/2-\eta)s}.
\]
Enlarging the constant for bounded $X$ concludes the proof.
\end{proof}

\section{Divisors of a shifted product}\label{sec:shifts}

The sum over all greatest common divisors gives a particularly
simple main term for linear congruences. For every integer $a$ (including zero) and every
positive integer $b$, write
\[
            M_q(n;a,b)=\frac{\ind_{(bn,q)=(a,q)}}{\ph(q/(a,q))}.
\]

\begin{cor}\label{cor:affine}
Under the hypotheses of Theorem~\ref{th:tuple} one has
\begin{equation}\label{eq:affine}
 \sum_{q\le X^{1/2+\eta}}
 \sup_{a,b,f,I}
 \abs{\sum_{n\in I} f(n)\left(\ind_{q\mid bn-a}
                                     -M_q(n;a,b)\right)}
                           \ll X^{1-\sigma}.
\end{equation}
The supremum is over $1\le |a|,b\le X^\kappa$,
$f$ as in Corollary~\ref{cor:mult} and intervals $I\subseteq(0,X]$.
No coprimality is required of $a,b,q$.
\end{cor}

\begin{proof}
The following identity also holds for $a=0$. For fixed $n$, multiplying its residue by a uniformly chosen
unit modulo $q$ gives the uniform distribution among residues
of greatest common divisor $(n,q)$ with $q$. This follows
from the surjectivity of reduction of units to any divisor
of $q$, or directly from the Chinese remainder theorem.
After multiplication by $b$ the same assertion holds with
$(bn,q)$. Hence
\begin{equation}\label{eq:orbit}
  \ind_{q\mid bn-a}-M_q(n;a,b)
              =\sum_{\substack{s\bmod q\\bs\equiv a\bmod q}}
                         D_q(n;s).
\end{equation}
Return to $1\le |a|,b\le X^\kappa$. For each $s$ on the
right, $d=(s,q)$ divides $a$.
Now $r=s/d$ is a unit modulo $q/d$ and $br\equiv a/d\bmod{q/d}$.
Divide by $e=(b,q/d)$, which divides $a/d$. This gives
\eqref{eq:R} modulo $(q/d)/e$ with pair $a/(de),b/e$,
both coprime to this modulus. Thus every summand is covered
by Corollary~\ref{cor:mult}. The bound is uniform over the
subsets of classes selected by the equation $bs\equiv a\bmod q$.
\end{proof}

\subsect{Congruences on the complementary divisor}
A divisor $q$ of $bn-a$ and its partner $(bn-a)/q$ can
both carry weights. For any positive integer $\ell$ and
$0\le v<\ell$, define
\[
  R_{q,\ell,v}(a,b;f,I)=
   \sum_{n\in I} f(n)
   \left(\ind_{bn\equiv a+vq\bmod{q\ell}}
       -M_{q\ell}(n;a+vq,b)\right).
\]
The congruence requires $q\mid bn-a$ and
$(bn-a)/q\equiv v\bmod\ell$.

\begin{cor}\label{cor:pair}
Under the hypotheses of Theorem~\ref{th:tuple} there are
$\rho,t>0$ such that
\begin{equation}\label{eq:pair}
 \sum_{q\le X^{1/2+\eta}}\sum_{\ell\le X^\rho}
 \ \max_{1\le |a|,b\le X^\rho}
 \sum_{v=0}^{\ell-1}\sup_{f,I}
            |R_{q,\ell,v}(a,b;f,I)|
                      \ll X^{1-t},
\end{equation}
where $f,I$ are as in Corollary~\ref{cor:affine}.
\end{cor}

\begin{proof}
Choose $\eta<\theta<1/96000$, take $\kappa_0,\sigma_0$
from Corollary~\ref{cor:mult} at $\theta$, and fix
$0<\rho<\min(\theta-\eta,\kappa_0/2)$.
Write $Q=q\ell$. For each $v$, expand \eqref{eq:orbit}
at modulus $Q$ with $a$ replaced by $a+vq$.
As $v$ varies the sets of solutions are disjoint, since
$q\ell\mid q(v-v')$ implies $v=v'$ in this range.
Every solution $s\bmod Q$ satisfies
\[
                    b\ell s\equiv a\ell\bmod Q .
\]
Thus all the classes in the expansion are admitted at
modulus $Q$ by the argument after \eqref{eq:orbit}, with
$|a\ell|,b\ell\le X^{2\rho}$. This use of the small numerator
$a\ell$ works even when $a+vq$ is large or zero.
Apply Corollary~\ref{cor:mult}, noting that $Q\le X^{1/2+\theta}$
and each $Q$ occurs at most $\tau(Q)$ times. This gives
\eqref{eq:pair} with any $t<\sigma_0$.
\end{proof}

\subsect{The shifted sum}
Take $0<\kappa'<\min(\kappa,2\eta)$.
For fixed $1\le |a|,b\le X^{\kappa'}$, the smaller divisor
$q$ in a factorization of $bn-a>0$ satisfies
$q\le\sqrt{bX+|a|}\le X^{1/2+\eta}$ for large $X$.
It follows that
\begin{align}
  \sum_{\substack{n\le X\\bn>a}}f(n)\tau(bn-a)
   &=2\sum_{q\le\sqrt{bX+|a|}}
         \ \sum_{\substack{1\le n\le X\\bn-a\ge q^2}}
                           f(n)M_q(n;a,b)
          +O(X^{1-\sigma'}),\label{eq:shift}
\end{align}
for some $\sigma'>0$. Indeed the terms with $bn-a$ a square
cost $\les X^{(1+\kappa')/2}$ by the divisor bound. The same
argument allows a weight of modulus at most one on the
smaller divisor on both sides. We may further restrict
$(bn-a)/q$ to an interval chosen separately for each $q$,
since this gives another interval in $n$. If also
$\kappa'\le\rho$, we may weight the larger divisor by a
function of modulus at most one and period $\ell\le X^\rho$
depending on $q$. For a weight $w_q$ we then replace
$M_q(n;a,b)$ in \eqref{eq:shift} by
\[
       \sum_{0\le v<\ell} w_q(v)M_{q\ell}(n;a+vq,b),
\]
using Corollary~\ref{cor:pair} and decreasing $\sigma'$ if necessary.

Formula~\eqref{eq:shift} keeps the local average as a sum.
The absolute values in \eqref{eq:affine} allow a different
shift for each divisor even when the resulting sum has no
interpretation as a single shifted convolution.

\subsect{Why the exceptional set is shared}
In \eqref{eq:mult} one cannot let the whole set $\cP$ vary
with $q$, even for $k=1$ and the single class $1$.
To see this take $\delta=1/8$, $q\sim X^{1/3}$ and
\[
 \cP_q=\{p\text{ prime}:\ X/2<p\le X,\ p\equiv1\bmod q\}.
\]
It satisfies \eqref{eq:sparse} since it contains
$O(X^{2/3})$ elements. Put $W=1$ and compare the constant
function 1 with the indicator of having no prime divisor
in $\cP_q$. Both functions would be allowed. On $(X/2,X]$
their difference is the indicator of the primes in $\cP_q$.
Its discrepancy in the class 1 is
$|\cP_q|(1-1/\ph(q))$. The classical Bombieri--Vinogradov
theorem \cite{Bombieri,Vino} and the prime number theorem give
\[
          \sum_{q\sim X^{1/3}}|\cP_q|\gg X/\log X,
\]
since $\sum_{q\sim X^{1/3}}1/\ph(q)\gg1$. This contradicts
any power saving. The size bound on $W$ in
\eqref{eq:Wtail} prevents such a selection.

\Needspace{6\baselineskip}
\subsect{Acknowledgements}
I thank Runbo Li for suggesting the application in
\cite[p.~3]{Li} and William Zhou for the argument in
\cite{Zhou} that led to the estimate for central products.

\Needspace{8\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, literature search,
programming and internal reviews.
No part is claimed to have been verified and understood by a human.
The file \texttt{Tuples.lean} proves the uniformity of the unit
action on a fixed gcd class and the identity \eqref{eq:orbit}
(\texttt{Tuples.uniform} and \texttt{Tuples.affine}).
It uses Lean~4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
The program \texttt{tuples\_checks.py} tests finite examples
of the divisor expansion, allocation and local means.
The analytic estimates are outside these checks.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{3.5pt plus 0.3pt}
\setlength{\parskip}{0pt}\raggedright

\bibitem{Arzeno}
L.~Arzeno, \emph{A double spectral large sieve for trilinear
Kloosterman fractions, unbalanced convolutions, and the twisted second
moment of $\zeta(\tfrac12+it)$ up to $T^{164/303}$}, version 1.1.0,
Zenodo, 2026. \doi{10.5281/zenodo.25544864}.

\bibitem{Bombieri}
E.~Bombieri, \emph{On the large sieve}, Mathematika \textbf{12}
(1965), 201--225. \doi{10.1112/S0025579300005313}.

\bibitem{Drappeau}
S.~Drappeau, \emph{Sums of Kloosterman sums in arithmetic
progressions, and the error term in the dispersion method},
Proc. Lond. Math. Soc. \textbf{114} (2017), 684--732.
\doi{10.1112/plms.12022}. Cited version \arp{1504.05549v4}.

\bibitem{DT}
S.~Drappeau and B.~Topacogullari,
\emph{Combinatorial identities and Titchmarsh's divisor problem
for multiplicative functions}, Algebra Number Theory
\textbf{13} (2019), 2383--2425. \doi{10.2140/ant.2019.13.2383}.
Cited version \arp{1807.09569v2}.

\bibitem{FKM3}
\'E.~Fouvry, E.~Kowalski and Ph.~Michel,
\emph{On the exponent of distribution of the ternary divisor function},
Mathematika \textbf{61} (2015), 121--144.
\doi{10.1112/S0025579314000096}. Cited version \arp{1304.3199v2}.

\bibitem{FR}
\'E.~Fouvry and M.~Radziwi\l\l, \emph{Level of distribution of
unbalanced convolutions}, Ann. Sci. \'Ec. Norm. Sup\'er. (4)
\textbf{55} (2022), 537--568. \doi{10.24033/asens.2501}. Cited version
\arp{1811.08672v1}.

\bibitem{GM}
L.~Grimmelt and J.~Merikoski, \emph{The divisor function along
arithmetic progressions and binary cubic polynomials},
\arp{2508.17979v2}.

\bibitem{Li}
R.~Li, \emph{Divisor functions in arithmetic progressions up to
$1/2+10^{-8}$ with fixed residue classes}, 2026.
\hc{2612.09735v1}.

\bibitem{Nguyen}
D.~T.~Nguyen, \emph{Generalized divisor functions in arithmetic
progressions: I}, J. Number Theory \textbf{227} (2021), 30--93.
\doi{10.1016/j.jnt.2021.03.021}. Cited version \arp{2308.06839v1}.

\bibitem{PascadiFractions}
A.~Pascadi, \emph{Sums of Kloosterman fractions and applications}.
\arp{2611.34917v1}.

\bibitem{Pairs}
B.~Pouly, \emph{Kloosterman fractions, convolutions in a fixed
residue class and the twisted second moment of zeta},
Zenodo (2026). \doi{10.5281/zenodo.25566637}.

\bibitem{Projection}
B.~Pouly, \emph{Lower-order terms in shifted divisor sums
and products in arithmetic progressions},
Zenodo (2026). \doi{10.5281/zenodo.25662119}.

\bibitem{Cubic}
B.~Pouly, \emph{The cubic norm of a convolution and primes in a fixed
residue class}, Zenodo (2026).
\doi{10.5281/zenodo.25699099}.

\bibitem{Heights}
B.~Pouly, \emph{Primes in short intervals and residue classes
of small rational height}, Zenodo (2026).
\doi{10.5281/zenodo.25700054}.

\bibitem{Sharma}
P.~Sharma, \emph{Bilinear sums with $\mathrm{GL}(2)$ coefficients
and the exponent of distribution of $d_3$}, Proc. Lond. Math. Soc.
\textbf{128} (2024), e12589. \doi{10.1112/plms.12589}.
Cited version \arp{2303.06087v3}.

\bibitem{Topa}
B.~Topacogullari, \emph{The shifted convolution of generalized
divisor functions}, Int. Math. Res. Not. IMRN (2018), 7681--7724.
\doi{10.1093/imrn/rnx111}. Cited version \arp{1605.02364v1}.

\bibitem{Vino}
A.~I.~Vinogradov, \emph{On the density conjecture for
Dirichlet $L$-series}, Izv. Akad. Nauk SSSR Ser. Mat.
\textbf{29} (1965), 903--934. English translation, Amer.
Math. Soc. Transl. (2) \textbf{82} (1969), 9--46.
\doi{10.1090/trans2/082/02}.

\bibitem{WXZ}
F.~Wei, B.~Xue and Y.~Zhang, \emph{General divisor functions in
arithmetic progressions to large moduli}, Sci. China Math.
\textbf{59} (2016), 1663--1668. \doi{10.1007/s11425-016-0355-4}.
Cited version \arp{1512.01470v1}.

\bibitem{WrightI}
T.~Wright, \emph{Trilinear Kloosterman fractions I: partially fixed
moduli and unbalanced convolutions}, Int. J. Number Theory, published
online in 2026. \doi{10.1142/S1793042127500035}. Cited version
\arp{2604.25177v2}.

\bibitem{Zhou}
W.~Zhou, \emph{Third-order uniformity and primes in a fixed
residue class}, 2026. \hc{2612.09480v1}.
\end{thebibliography}
\end{document}